\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={PPT states that multiply every Schmidt number},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[PPT states that multiply every Schmidt number]{PPT states that multiply every Schmidt number}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 12, 2026}
\begin{document}

\newcommand{\SN}{\operatorname{SN}}
\newcommand{\SR}{\operatorname{SR}}
\newcommand{\BP}{\operatorname{BP}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\TT}{\mathsf T}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\Sc}{\mathcal S}

\begin{abstract}
For every integer $s\ge2$ we exhibit a PPT state
$\tau$ of Schmidt number $s$ such that tensoring
with $\tau$ multiplies the Schmidt number of
\emph{every} finite bipartite state by $s$.
The same state converts $2s$-block positivity
of an arbitrary Hermitian operator into
two-block positivity after tensoring, in both
directions. The partial transpose of $\tau$
has Schmidt number two and can be positive
definite and arbitrarily close to separable.
It is one fixed optimal auxiliary state for
one-copy activation under a transposed
Schmidt-number budget. The construction uses
a known family of Ishizaka and Piani--Mora.
We characterize the two-way positivity test
by stochastic local conversion in the limit,
and compute exact finite-copy success
probabilities for the family.
\end{abstract}
\maketitle

\section{A mixed state that acts exactly on rank}

All spaces are finite-dimensional complex spaces.
In tensor products of bipartite systems, Alice
holds all first factors and Bob all second
factors. For a pure ket $x$, write $\SR(x)$ for
the rank of its coefficient matrix and
$\SR(0)=0$. A positive operator has Schmidt number
$\SN\le r$ when it can be written as a sum of
$\proj{x}$ with $\SR(x)\le r$. Call this cone
$\Sc_r$. It is closed since its trace-one section
is the convex hull of a compact set of pure
projectors. Write $\BP_r$ for the dual cone of
Hermitian operators nonnegative on all such kets.
The transpose of Bob's systems is denoted by
$\Gamma$. A state is PPT if $\rho^\Gamma\ge0$.

Schmidt numbers are submultiplicative, by taking
product ensembles, and strict inequality is
possible even on identical factors \cite{TH,YC}.
We ask whether a mixed PPT entangled state can
attain equality against every partner.

For a positive integer $j$ put
\[
     \phi_j=j^{-1/2}\sum_{i=1}^j\ket{ii},
       \qquad P_j=\proj{\phi_j},\qquad
               Q_j=(I-P_j)/(j^2-1)\quad(j>1).
\]
Choose integers $a,s\ge2$, put $b=as$ and take
\begin{equation}\label{eq:tau}
  \tau=(1-p)Q_a\otimes Q_b+pP_a\otimes P_b,
       \qquad 0<p\le p_*=\frac1{ab+b-a}.
\end{equation}
Each party holds an $a$-level and a $b$-level
system. These states are a special case of
\cite{Ish,PM,LH,HLLM}. The same $\tau$ works
for all inputs and every tensor power below.

\begin{theorem}\label{th:main}
The state $\tau$ is PPT and
$\SN(\tau)=s$, $\SN(\tau^\Gamma)=2$.
For every bipartite state $\xi$ and every
integer $n\ge1$,
\begin{equation}\label{eq:mul}
     \SN(\xi\otimes\tau^{\otimes n})
                         =s^n\SN(\xi).
\end{equation}
For every bipartite Hermitian operator $W$,
\begin{equation}\label{eq:dual}
  W\otimes\tau^{\otimes n}\in\BP_l
        \quad\Longleftrightarrow\quad
                W\in\BP_{l s^n},
            \qquad a\mid l,\quad l\ge1 .
\end{equation}
The tests on $W$ range over all input dimensions.
For $p<p_*$ the physical auxiliary state
$\tau^\Gamma$ in the activation application is
positive definite. Both states approach separable
states as $p$ decreases to zero.
\end{theorem}

Taking $a=2$ gives local dimension $4s$.
Park \cite[Corollary 4.5 and its proof]{Park}
already obtains the pair $(s,2)$ at local
dimension $2s$ in a symplectic family.
This construction need not maximize Schmidt
number at a given dimension. Johnston and Lovitz
\cite{JL} construct PPT states whose Schmidt
number approaches the smaller local dimension
in ratio. Here the target is multiplicativity
against arbitrary partners and an exact converse
for tensor tests. We specify why a rank defect
matters in Section~\ref{sec:limit}.

\begin{theorem}\label{th:prob}
For integers $n,l\ge1$ with $a\mid l$ the optimal
success probability of
\begin{equation}\label{eq:success}
            P_l\otimes\tau^{\otimes n}
                       \longrightarrow P_{l s^n}
\end{equation}
is $p^n$, both for local operations with classical
communication (LOCC) and for separable operations.
Here the target is exact conditional on success
and the auxiliary states may be consumed.
\end{theorem}

In both theorems divisibility by $a$ suffices
regardless of $n$. The conversion uses a factor
of the growing pure output at each step.

\subsection*{Origins of the argument}

Ishizaka \cite{Ish} gives a stochastic PPT
transformation of maximally entangled states
and implements it using a supplied entangled
PPT operator. After normalization the operator
there is \eqref{eq:tau} at $p_*$, up to ordering.
That implementation chooses two specified Bell
outcomes, with probability $p_*/a^2$ for the
normalized auxiliary state. Teleportation keeping
all correctable outcomes yields $p_*$ here.
Vollbrecht and Wolf \cite{VW} already point
out the square-dimension gain from matching
Bell outcomes in their activation protocol.
The larger success probability in \cite{Ish} for
stochastic PPT maps refers to a different class
of operations. We optimize with a specified
finite supply and LOCC or separable operations.

The forward tensor estimate from input order
$ls$ to output order $l$ is Clarisse's
lemma \cite{Cl}, also used in \cite{PM}.
Vollbrecht and Wolf \cite{VW} give universal
activators of arbitrarily small entanglement.
Eggeling et al.\ \cite{EV} study PPT operations
and raise the question of assistance by PPT
states. Kraus, Lewenstein and Cirac \cite{KLC}
treat assisted activation with tensor witnesses.
For \eqref{eq:tau}, Huber, Lami, Lancien
and M\"uller-Hermes \cite{HLLM} give the lower
bound $s$ at $p_*$ and an upper bound of four
after transposition. A wider calculation of the
two Schmidt numbers appears in \cite{Rect}.
We give short direct proofs for the divisible
dimensions needed here. The crucial property is
saturation of the elementary rank bound by a
fixed PPT resource. This supplies the converse,
the cost theorem and \eqref{eq:mul}.

\section{A general conversion criterion}

The cone identity below is a state formulation
of generated mapping cone duality. Johnston,
Skowronek and St{\o}rmer \cite[Section 3]{JSS}
interpret the generated cone through separable
outputs of a Choi matrix and distillation of the
identity channel. See also Kye \cite[Theorem 3.2
and Proposition 3.3]{Kye} for tensor positivity
and generation by a single rank-bounded map.
We include the rectangular calculation to track
the transpose, normalized limit and reduction to
one approximating filter.

For bipartite kets, a product linear map cannot
increase Schmidt rank. A successful separable
operation is a trace-nonincreasing sum of product
Kraus operations. It takes $\Sc_r$ into $\Sc_r$.
Any one product filter can be implemented up to
a scalar by local contractions with postselection.
When we say a transformation to a pure state is
possible in the limit, we allow a sequence of
product filters with nonzero, possibly vanishing,
success probabilities and normalized outputs
converging in trace norm.

\begin{proposition}\label{pr:general}
Let $\eta$ be any state of Schmidt number at most
$s$, and $l\ge1$. The following are equivalent.
\begin{enumerate}
\item For all Hermitian $W$ on all bipartite
systems,
\[
       W\otimes\eta\in\BP_l
                \quad\Longleftrightarrow\quad W\in\BP_{ls}.
\]
\item The equivalence holds for $W$ on
$\CC^{ls}\otimes\CC^{ls}$ alone.
\item $P_l\otimes\eta$ can be converted into
$P_{ls}$ in the limit.
\end{enumerate}
Any of these implies $\SN(\xi\otimes\eta)=s\SN(\xi)$
for every $\xi$.
\end{proposition}

\begin{proof}
For target spaces $\HH_A,\HH_B$ and resource
spaces $\KK_A,\KK_B$ consider the cone generated by
\begin{equation}\label{eq:filter}
  (C\otimes D)(P_l\otimes\eta^\TT)(C\otimes D)^* ,
\end{equation}
where $\TT$ is full transpose,
$C:\CC^l\otimes\KK_A\to\HH_A$ and analogously
for $D$. It lies in $\Sc_{ls}$. Its dual consists
exactly of $W$ with $W\otimes\eta\in\BP_l$.
Indeed for basis indices $i,\alpha$ of
$\HH_A,\KK_A$ and $j,\beta$ of $\HH_B,\KK_B$,
put
\[
  x_{i\alpha,j\beta}=l^{-1/2}
                 \sum_{h=1}^l C_{i,h\alpha} D_{j,h\beta}.
\]
These are exactly the coefficient arrays of kets
of rank at most $l$. Expanding indices gives the
expectation of $W\otimes\eta$ on $x$ as the trace
of $W$ against \eqref{eq:filter}. The full
transpose in the formula follows from this order
of contraction.

Statement (1) gives (2). By closed-cone duality,
(2) implies that in the indicated dimensions the
closure of the filter cone is $\Sc_{ls}$. Thus
$P_{ls}$ is a limit of normalized finite sums
of the form \eqref{eq:filter}. Select one term
from each sum with at least the average normalized
overlap with $P_{ls}$. Its overlap tends to one,
so the normalized term converges to $P_{ls}$ by
compactness and uniqueness at overlap one.
Conjugating both filters removes the transpose
on $\eta$, since $P_l,P_{ls}$ are real. This
proves (3).

Conversely (3) gives the same limit with
$\eta^\TT$ by conjugation. Any nonzero ket
of rank at most $ls$ in any target dimensions
is a product-linear image of $\phi_{ls}$. Thus
the closed filter cone contains its projector.
This gives equality with $\Sc_{ls}$ and proves (1).

Finally
\begin{equation}\label{eq:pure}
           \SN(P_j\otimes\xi)=j\SN(\xi).
\end{equation}
Every ket in any positive ensemble lies in the
support of its sum. Here that means it is of
the form $\phi_j\otimes y$ and its rank is
$j\SR(y)$. The ensemble induces one of $\xi$.
This proves \eqref{eq:pure} including the lower
bound. Apply the filters in (3) with $\xi$
left alone. Closedness of the Schmidt cones
on normalized outputs gives
\[
    l\SN(\xi\otimes\eta)
       \ge ls\SN(\xi).
\]
The reverse inequality follows from product
ensembles. This proves the last claim.
\end{proof}

This equivalence concerns a test on all
Hermitian operators. No implication from
multiplicativity alone to the existence of
such filters is needed.

\section{An explicit PPT resource}

\begin{lemma}\label{le:cost}
For \eqref{eq:tau} we have $\SN(\tau)=s$ and
$\SN(\tau^\Gamma)=2$. The transpose is positive
definite when $p<p_*$.
\end{lemma}
\begin{proof}
For one pair write $F_j$ for swap. Since
$P_j^\Gamma=F_j/j$, on the joint signs
$\sigma,\epsilon=\pm1$ the eigenvalues of
$\tau^\Gamma$ are
\[
     \frac1{ab}\left(
       \frac{1-p}{(a+\sigma)(b+\epsilon)}
                         +p\sigma\epsilon\right).
\]
The tight condition is the sign choice $+,-$,
giving precisely $p\le p_*$.

We use the local twirls under independent
$U\otimes\bar U$ or, after transposition,
$U\otimes U$ on the pairs. The former preserves
the weight on $P_j$ and averages the complement
to its normalized identity. This is the
scalar/traceless splitting of unitary conjugation
on matrices. Diagonal phases, permutations
and two-dimensional rotations generate all
traceless matrix units and diagonal differences
from any nonzero traceless matrix. The latter
twirl is determined instead by the swap
expectation by transposing the former identity.
On two pairs use the joint sector weights.
Such averages are convex combinations of
local unitaries by compactness. In particular
$Q_j$ is the twirl of a product of orthogonal
coordinate kets.

Take $s$ orthogonal maximally entangled kets
on $\CC^a\otimes\CC^b$, each matching the
first factor to a disjoint group of $a$ levels
of the second factor. Write $J$ for the sum
of their projectors. Then
\[
         \tr_b J=(s/a)I_a,\qquad
         \tr_a J=I_b/a .
\]
Use $J/\sqrt s$ as a coefficient matrix, with
row indices on Alice and column indices on Bob.
The ket has rank $s$ and norm one. Since $J$
has scalar partial traces, the ket has only
the two sectors in \eqref{eq:tau}: its component
in each scalar times traceless sector vanishes.
The all-scalar weight is
$|\tr J|^2/(sab)=1/a^2$. Twirl and mix with
the separable first term of \eqref{eq:tau}
to obtain $\tau$, since $p_*\le1/a^2$.

Conversely, contraction with $\bra{\phi_a}$
on the first pair sends $\tau$ to the
unnormalized $pP_b$. This is a sum of $a$
product contractions at the ket level, so
it increases rank by at most a factor $a$.
Thus $a\SN(\tau)\ge b$, giving equality
in the upper bound.

The three swap expectations of $\tau^\Gamma$,
on the first pair, second pair and their
product, are $(pa,pb,pab)$. They can be
prepared by a mixture of the following four
Werner twirls with the weights shown:
\[
\begin{array}{lc}
 (1,1,1)&pa\\
 (0,1,0)&p(b-a)\\
 (0,0,1)&p(ab-a)\\
 (0,0,0)&1-p/p_* .
\end{array}
\]
Three use only local coordinate products with
equal or distinct letters on the indicated
pairs. The third row uses the rank-two vector
$(\ket{11}_A\ket{22}_B+\ket{22}_A\ket{11}_B)/\sqrt2$.
Thus $\SN(\tau^\Gamma)\le2$. The state is
entangled since its transpose is entangled,
so equality holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:prob}]
A resource $P_a$ teleports Alice's $a$-level
share of $\tau$ to Bob. For example, measuring
in the maximally entangled basis obtained from
the cyclic shift and phase unitaries gives a
known unitary correction on Bob's side for
every outcome. After correction he has both
members of the first pair and tests $P_a$.
This succeeds with probability $p$ and leaves
exactly $P_b$ across Alice and Bob.
Split $P_l=P_a\otimes P_{l/a}$ by local
relabelling before this step. It gives
$P_{ls}$ on success. Since $a\mid ls$,
the step repeats $n$ times with probability
$p^n$. The entangled seed makes the first-pair
test local. Directly projecting a shared pair
onto $P_a$ without that seed is not the protocol.

For the upper bound, distinguish each occurrence
of the separable summand $Q_a\otimes Q_b$ in
the expansion of $\tau^{\otimes n}$. Fix a
position and replace its factor by that summand
alone, leaving every other factor as $\tau$.
The input including $P_l$ then has Schmidt
number at most $ls^{n-1}$. This estimate
applies to the entire submixture at that
position. Refining the other positions first
could increase their individual Schmidt numbers. Its positive
contribution to an exact successful branch
must be supported on the target line, which
has rank $ls^n$. Hence that contribution
is zero. This holds for every position.
By positivity only the term with $n$ all-pure
choices can contribute to success. Its input
weight is $p^n$, giving the upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Lemma~\ref{le:cost} gives the required single-copy
numbers. Since $\SN(\tau^{\otimes n})\le s^n$,
the conversion in Theorem~\ref{th:prob} and
Proposition~\ref{pr:general} apply with
$\eta=\tau^{\otimes n}$. To use one product
filter, retain any successful Kraus branch of
positive probability. The pure target forces
every such output onto its line. This proves
\eqref{eq:mul} and \eqref{eq:dual}. At $p=0$
each pair on the first line of \eqref{eq:tau}
is separable, also after transposition.
\end{proof}

There is also a direct proof of \eqref{eq:mul}.
Contract all $n$ first pairs against $\phi_a$,
keeping the partner $\xi$ unchanged. This costs
a factor at most $a^n$ in Schmidt number and
leaves $p^n P_{b^n}\otimes\xi$. Apply
\eqref{eq:pure} and use product ensembles for
the other direction.

\begin{corollary}[Approximate targets]
Under the same hypotheses as Theorem~\ref{th:prob},
suppose a separable operation succeeds with
probability $q>0$ and conditional output $\zeta$
satisfying $\tr(P_{ls^n}\zeta)\ge1-\delta$.
Then
\[
         q\left(1-\frac{s+n-1}{s-1}\delta\right)
                               \le p^n .
\]
\end{corollary}
\begin{proof}
For each set $J$ of positions at which the
separable summand is used, write $g_J,e_J$
for the contributions of that exact pattern
to the successful trace against the target
projector and its orthogonal complement,
including the input probabilities.
They are nonnegative and $\sum_J e_J\le q\delta$.
A state of Schmidt number at most $ls^{n-1}$
has overlap at most $1/s$ with the target
by the trace inequality on a rank-bounded matrix.
Apply this to the entire submixture with a
fixed position $i$ separable. Thus
\[
       (s-1)\sum_{J\ni i}g_J\le\sum_{J\ni i} e_J .
\]
Sum over $i$. Every nonempty $J$ is counted at
least once and at most $n$ times, so
\[
    q\le p^n+\sum_{J\ne\varnothing}(g_J+e_J)
        \le p^n+\left(1+\frac n{s-1}\right)q\delta.
\]
This bound does not assert an optimum for
positive error.
\end{proof}

\section{One-copy activation with exact Schmidt costs}

Let $\rho$ be an arbitrary bipartite state.
Set
\[
     h(\rho)=\min\{\SR(x):\ip{x}{\rho^\Gamma x}<0\},
\]
using infinity for PPT states. The usual
one-copy distillability test is $h(\rho)\le2$
\cite{Cl,KLC}. We use this criterion as the
definition here. For clarity, a negative probe
of rank at most two is equivalent to a negative
partial transpose after local filtering to two
qubits, by factoring the probe into local images
of $\phi_2$ and conjugating the filter on Bob's
side. Product probes alone cannot have a negative
expectation on a transposed state.

\begin{theorem}\label{th:activation}
For every positive integer $s$, the following
are equivalent.
\begin{enumerate}
\item $h(\rho)\le2s$.
\item There is a PPT auxiliary state $\sigma$
with $\SN(\sigma^\Gamma)\le s$ for which
$\rho\otimes\sigma$ is one-copy distillable.
\item The tensor product is one-copy distillable
with a particular fixed $\sigma_s$ independent
of $\rho$ and its dimensions. Take a product
state for $s=1$. For $s\ge2$ take $\sigma_s=\tau^\Gamma$
from \eqref{eq:tau} with $a=2$.
\end{enumerate}
For any input with $2<h(\rho)<\infty$ the
minimum possible Schmidt numbers of the
auxiliary state and of its transpose among PPT auxiliaries are
simultaneously $2$ and $\lceil h(\rho)/2\rceil$.
One may require the auxiliary state to be
positive definite and arbitrarily close to
separable.
\end{theorem}

\begin{proof}
For (2) to imply (1), a rank-two probe negative
on $\rho^\Gamma\otimes\sigma^\Gamma$ is negative
on at least one pure summand of the second
factor from an ensemble of ranks at most $s$.
Contracting that ket gives a negative probe
on $\rho^\Gamma$ of rank at most $2s$. This
is the tensor estimate in \cite{Cl}. The
converse with the fixed state is
\eqref{eq:dual}. A separable auxiliary state
cannot help if $h(\rho)>2$, as one can take
$s=1$ in the same contraction. The remaining
claims follow from Lemma~\ref{le:cost}.
\end{proof}

\begin{corollary}
Fix $s\ge2$ and a single state $\sigma_s$
as in Theorem~\ref{th:activation}. For all
$n\ge0$,
\[
     h(\rho\otimes\sigma_s^{\otimes n})\le2
               \quad\Longleftrightarrow\quad
                        h(\rho)\le2s^n .
\]
In particular on a system with smaller local
dimension $d\ge3$, the least uniform transposed
Schmidt number budget for all NPT inputs is
$\lceil d/2\rceil$.
\end{corollary}
\begin{proof}
At $n=0$ this is the identity. Otherwise use
\eqref{eq:dual} with $l=2$. For the last
claim the upper bound follows from $h(\rho)\le d$
on NPT states. To see sharpness take a Werner
state proportional to $I-(\alpha/d)F_d$ with
$1<\alpha\le d/(d-1)$, embedding locally if
necessary. Its partial transpose is proportional
to $I-\alpha P_d$. The largest squared overlap
of a unit rank-$j$ ket with $\phi_d$ is $j/d$
for $j\le d$, so $h(\rho)=d$.
\end{proof}

The copies counted by $n$ are auxiliary states.
The theorem neither tests distillability with
unbounded copies of $\rho$ alone nor implies
that an NPT bound entangled state exists.
It applies separately with $\rho$ replaced
by any fixed tensor power of an input.

\section{Cost, limits and checks}\label{sec:limit}

Chen, Yang and Tang \cite{CYT} give tensor
lower bounds with restrictions on product kets
in the ranges. The range here contains products.
Sen and Lami \cite[Theorems 3--4 and Appendix D]{SL}
give exact multiplication on identical copies
for a family of mixed flower states. The statement
here applies to a PPT factor against any partner.

The zero-error entanglement cost measured by
the logarithm of the required maximally
entangled dimension is $\log_2\SN$, as in
\cite{YC}. In one direction this follows from
monotonicity under local operations. In the
other, publicly sample a ket of an optimal
ensemble and use a maximally entangled pair
to teleport its Schmidt support. Hence
\eqref{eq:mul} gives exact additivity with
every partner, also after regularization.
In particular the regularized zero-error cost
of $\tau$ is $\log_2 s$. Its cost with vanishing
error is at most $p\log_2(ab)$. To see this,
independently coordinate the choices of the
two summands in \eqref{eq:tau}. Prepare the
separable choices for free and use dimension
$ab$ for each pure choice. Cutting off the
number of pure choices above $(p+\epsilon)n$
changes the state by trace norm at most twice
the tail probability, tending to zero.
This bound can be made arbitrarily small at
fixed $s$ by taking $p$ small. Consequently
the exact multiplicativity assertion is highly
sensitive to the error convention.

\begin{proposition}\label{pr:defect}
A positive definite entangled state $\eta$ cannot
multiply every Schmidt number by $\SN(\eta)$.
\end{proposition}
\begin{proof}
Write $s=\SN(\eta)>1$. A positive definite
element of $\Sc_s$ is interior to $\Sc_{s+1}$.
Indeed if a supporting functional vanished on
it, it would vanish on each pure projector of
a rank-bounded ensemble. For each such ket
$x$ and each product ket $y$, the expectation
on $x+t y$ is nonnegative for all complex $t$.
Its first derivative in both real directions
vanishes at zero. Thus the functional, written
as a Hermitian matrix, annihilates $x$ since
the product kets span. The ensemble kets span
by positive definiteness, a contradiction.

Choose a positive definite separable two-qubit
state $\xi_0$ approached by entangled
$\xi_j$. For instance take the twirls
$(1-p)Q_2+pP_2$ at $p=1/2$ and from above.
At equality one can twirl identical real
coordinate kets to get $\xi_0$, and larger
$p$ gives a negative partial transpose.
Now $\eta\otimes\xi_0$ is positive definite
in $\Sc_s$, so $\SN(\eta\otimes\xi_j)\le s+1<2s$
for all sufficiently large $j$. This contradicts
universal multiplication.
\end{proof}

The positive definite assertion for the auxiliary
state in Theorem~\ref{th:activation} concerns
$\tau^\Gamma$. The state multiplying Schmidt numbers
is $\tau$ itself, of deficient rank. With rational
$p$ all input matrices in \eqref{eq:tau} and their
transposes have rational entries. The checks in
\texttt{proofs/verify/multiplier.py} concern the sector
identities, filter normalization, finite powers
and elementary examples. The universal converses
are proved by the cone and support arguments.

\subsection*{Verification and disclosure}
The accompanying Lean~4 proofs cover the exact multiplier,
the two-way tensor test, the activation thresholds and the
optimal success probability. For the last claim the formal
proof constructs a finite one-way protocol and proves an
upper bound for a larger class of maps. The general limit
criterion, the approximate-target bound and the asymptotic
arguments rely on the written proofs. The verification guide
describes the definitions and the scope of the checks.

OpenAI Codex contributed extensively to the mathematical
arguments, formalization, computation and writing. This
preprint is primarily AI-generated and has not undergone
human review.


\begin{thebibliography}{99}
\bibitem{Cl} L.~Clarisse, \emph{The distillability
problem revisited}, \arx{quant-ph/0510035}.
\bibitem{CYT} L.~Chen, Y.~Yang and W.-S.~Tang,
\emph{Schmidt number of bipartite and multipartite
states under local projections}, \arx{1609.05100}.
\bibitem{EV} T.~Eggeling et al., \emph{Distillability
via protocols respecting the positivity of partial
transpose}, \arx{quant-ph/0104095}.
\bibitem{HLLM} M.~Huber, L.~Lami, C.~Lancien and
A.~M\"uller-Hermes, \emph{High-dimensional entanglement
in states with positive partial transposition},
\arx{1802.04975}.
\bibitem{Ish} S.~Ishizaka, \emph{Bound entanglement
provides convertibility of pure entangled states},
\arx{quant-ph/0403016}.
\bibitem{JL} N.~Johnston and B.~Lovitz, \emph{PPT
states of almost maximal Schmidt number}, \arx{2609.11849}.
\bibitem{JSS} N.~Johnston, {\L}.~Skowronek and
E.~St{\o}rmer, \emph{Generation of mapping cones
from small sets}, \arx{1209.0437}.
\bibitem{KLC} B.~Kraus, M.~Lewenstein and J.~I.~Cirac,
\emph{Characterization of distillable and activable
states using entanglement witnesses}, \arx{quant-ph/0110174}.
\bibitem{Kye} S.-H.~Kye, \emph{Compositions and
tensor products of linear maps between matrix
algebras}, \arx{2204.02516}.
\bibitem{LH} L.~Lami and M.~Huber, \emph{Bipartite
depolarizing maps}, \arx{1603.02158}.
\bibitem{Rect} J.~McBee, \emph{Schmidt numbers of
bipartite depolarizing channels with positive
partial transpose}, companion draft.
\bibitem{Park} S.-J.~Park, \emph{$k$-Positivity
and high-dimensional bound entanglement under
symplectic group symmetries}, \arx{2602.09860}.
\bibitem{PM} M.~Piani and C.~Mora, \emph{Class of
PPT bound entangled states associated to almost
any set of pure entangled states}, \arx{quant-ph/0607061}.
\bibitem{SL} S.~Sen and L.~Lami, \emph{Entanglement
of flower states}, \arx{2608.02587}.
\bibitem{TH} B.~M.~Terhal and P.~Horodecki,
\emph{A Schmidt number for density matrices},
\arx{quant-ph/9911117}.
\bibitem{VW} K.~G.~H.~Vollbrecht and M.~M.~Wolf,
\emph{Activating NPPT distillation with an
infinitesimal amount of bound entanglement},
\arx{quant-ph/0201103}.
\bibitem{YC} Q.~Yue and E.~Chitambar, \emph{The
zero-error entanglement cost is highly non-additive},
\arx{1808.10516}.
\end{thebibliography}
\end{document}